\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[a4paper,textwidth=154mm,textheight=245mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{tikz,enumitem,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Dimension Gaps and Haagerup--Izumi Recognition from Rank-Two Module Categories},
  pdfauthor={Ce Shen},
  pdfsubject={Quadratic dimension gap and spectral rigidity for extremal rank-two module categories},
  pdfkeywords={fusion category, rank-two module category, quantum permutation group,
    formal codegree, spectral rigidity, quadratic unit, Haagerup-Izumi fusion rules}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.15em,topsep=4pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheoremstyle{mainresult}{9pt}{7pt}{\itshape}{}{\bfseries}{.}{\newline}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{mainresult}
\newtheorem{mainthm}{Theorem}
\renewcommand{\themainthm}{\Alph{mainthm}}
\newenvironment{main}[1][]{%
  \begin{mainthm}[#1]%
  \bookmark[level=2,dest=mainthm.\arabic{mainthm}]{Theorem \themainthm. #1}%
}{\end{mainthm}}
\newtheorem{maincor}{Corollary}[mainthm]
\newenvironment{consequence}[1][]{%
  \begin{maincor}[#1]%
  \bookmark[level=3,dest=maincor.\arabic{mainthm}.\arabic{maincor}]{Corollary \themaincor. #1}%
}{\end{maincor}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{observation}{Remark}
\newcommand{\D}{\mathcal D}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\FP}{\operatorname{FPdim}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\iEnd}{\underline{\operatorname{End}}}
\newcommand{\iHom}{\underline{\operatorname{Hom}}}
\newcommand{\Zr}{Z_{\mathrm r}}
\newcommand{\Zl}{Z_{\mathrm l}}
\newcommand{\NXreg}{N_X^{\mathrm{reg}}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Comod}{\operatorname{Comod}}
\newcommand{\Vect}{\operatorname{Vec}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\ot}{\otimes}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\tpose}{^{\mathsf T}}
\newcommand{\bk}[2]{[#1:#2]}

\newcommand{\calO}{\mathcal O}
\newcommand{\ddim}[1]{\lvert #1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    {\small\scshape\authors\par}
    \vspace{4pt}
    \footnotesize
    \def\address##1##2{##2\par}
    \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}
    \addresses
  \end{center}
  \global\let\addresses\@empty
}
\makeatother

\title[Dimension gaps and Haagerup--Izumi recognition]{Dimension Gaps and Haagerup--Izumi Recognition\\
  from Rank-Two Module Categories}
\author[Ce Shen]{\href{https://orcid.org/0000-0002-3549-1757}{Ce Shen}}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 18, 2026}
\begin{document}
\begin{abstract}
We prove a dimension gap for complex fusion categories $\mathcal D$
with an extremal rank-two module category. Let a self-dual simple
generator $X$ act on the two simple module objects by $Xs\simeq r$
and $Xr\simeq s\oplus r^{\oplus m}$. Suppose a connected separable
algebra $\mathbf1\oplus X$ admits $m$ distinct actions on $r$.
Write $t=\operatorname{FPdim}(X)$ and $\Delta_0=m(1+t^2)$.
If $m$ is odd and $t$ is a fundamental unit, then
\[
  \operatorname{FPdim}(\mathcal D)=\Delta_0
  \qquad\text{or}\qquad
  \operatorname{FPdim}(\mathcal D)\ge\Delta_0^2.
\]
At the minimum $\mathcal D$ has the Haagerup--Izumi fusion rules.
These conclusions hold for all but $O(M^{1/5})$ odd parameters $m\le M$.

The proof combines the spectrum of an internal end with Galois
symmetry in the Drinfeld center, generalized Frobenius--Schur
indicators and a fifth-moment identity. Without the unit hypothesis
we prove automatic sphericality, reconstruct a quantum permutation
action and bound the dimension in the presence of a mixed simple.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Two fusion categories of different dimensions can induce the same
action of a simple generator on a rank-two module category. How far
apart must their dimensions be if one of them attains the minimum?
For the extremal actions studied here, we show that for almost every
odd parameter the next possible dimension is at least the square of
the minimum.

Let $\D$ be a complex fusion category generated by a self-dual simple
object $X$. Suppose a module category $\M$ has two simple objects
$s,r$ on which
\begin{equation}\label{eq:action}
 Xs\simeq r,\qquad Xr\simeq s\oplus r^{\oplus m},\qquad m\ge1 .
\end{equation}
We call the data \emph{extremal} if a connected separable algebra
$A=\one\oplus X$ admits $m$ distinct left actions on $r$. Put
\[
 t=\FP(X)=\frac{m+\sqrt{m^2+4}}2,\qquad
 \Delta=\FP(\D),\qquad \Delta_0=m(1+t^2).
\]

\begin{main}[Quadratic Dimension Gap and Haagerup--Izumi Recognition]\label{main:gap}
Suppose $m$ is odd and $t$ is a fundamental unit of $\Q(t)$. Then
\[
 \boxed{\quad \Delta=\Delta_0\qquad\text{or}\qquad \Delta\ge\Delta_0^2 .\quad}
\]
At $\Delta=\Delta_0$, the pair $(\D,X)$ has the Haagerup--Izumi fusion rules.
\end{main}

For odd $m$, \cite[Theorem E]{QF} identifies the fusion rules at
$\Delta=\Delta_0$. Theorem~\ref{main:gap} extends recognition to the
whole range $\Delta<\Delta_0^2$ when $t$ is fundamental.
In particular, $\Delta\le m^6$ suffices since
$\Delta_0^2=m^2(m^2+4)t^2>m^6$.

At $m=3$ the unit $t$ is fundamental by Lemma~\ref{lem:fund}
since $m^2+4=13$ is squarefree. The minimum is
$\Delta_0=(39+9\sqrt{13})/2\approx35.72$. Any larger dimension
must be at least $\Delta_0^2\approx1276.27$.

\Needspace{6\baselineskip}
By the \emph{Haagerup--Izumi fusion rules} we mean the based ring with
basis $\Gamma\sqcup\Gamma X$ for an abelian group $\Gamma$ of order $m$
and relations
\begin{equation}\label{eq:HI}
       Xg=g^{-1}X,\qquad X^2=\one+\sum_{g\in\Gamma}gX .
\end{equation}
Recognition determines the fusion rules up to the choice of $\Gamma$.
It makes no assertion about the associator.

\begin{consequence}[Density-One Recognition and Lucas Exceptions]\label{main:density}
For all but $O(M^{1/5})$ odd integers $m\le M$, the dimension gap
and recognition in Theorem~\ref{main:gap} hold. Among the odd primes up
to $M$ there are at most $O(\log M/\log\log M)$ exceptions. Every such
exception must be a Lucas number
\[
 m=\varphi^\ell-\varphi^{-\ell},\qquad
 \varphi=(1+\sqrt5)/2,\qquad \ell\ge5\ \text{prime}.
\]
\end{consequence}

\subsection{From algebra maps to the dimension gap}
The extremal data arise in counting algebra maps. If $A,B$ are
separable, $B$ is connected and there are $m>0$ unital algebra maps
$A\to B$, then $\FP(A)=m$ or $\FP(A)\ge1+t$ \cite[Theorem A]{EH}.
Equality at $1+t$ leads to \eqref{eq:action} and the $m$ actions
\cite[Corollary 3.3]{EH}. Conversely, the actions recover the maps
with $B=\iEnd_{\M}(r)$.

The lower bound $\Delta\ge\Delta_0$ holds for every $m$
\cite[Theorem A]{QF}. The example at $m=4$ illustrates why the
arithmetic of $t$ matters above the minimum. The generalized Haagerup category
for $C_2^2$ and the even part of the $4442$ subfactor give the same
action \eqref{eq:action}, but their dimensions are $\Delta_0$ and
$3\Delta_0$, respectively. Here $t=2+\sqrt5$ is the cube of a
fundamental unit. We return to the two spectra in Example~\ref{ex:4442}.

\subsection{The pure and mixed cases}
For a simple $Y$ write $Ys\simeq a_Ys\oplus b_Yr$. Then
$|Y|=\FP(Y)=a_Y+b_Yt$. Call $Y$ \emph{mixed} if both coefficients
are positive. Put
\[
 c=\sum_{Y\in\Irr(\D)} a_Y b_Y,\qquad
 \alpha=\frac{\Delta}{1+t^2}=\bigl|\iEnd_{\M}(s)\bigr|.
\]
In the \emph{pure case} $c=0$, the integral subcategory $\K$ and its
translate $X\K$ exhaust the simples. The decomposition $X^2=\one\oplus XQ$
defines the class $q=[Q]$ of an internal end in $\K$
\cite[Theorem C]{QF}. Its spectrum detects the minimum.

Let $\eta>1$ generate the units of the full ring of integers of
$\Q(t)$ modulo sign. Since $t$ has norm $-1$, we have $t=\eta^\ell$
for some odd $\ell\ge1$.

\begin{main}[Spectral Rigidity]\label{main:spectrum}
Suppose $c=0$. Then $q$ is central in $K_0(\K)$. Multiplication by
$q$ on the complexified ring is positive semidefinite in the basis of
simples, with simple largest eigenvalue $m$ and spectrum contained in
\[
 \{0\}\ \cup\
 \bigl\{\eta^i-\eta^{-i}:1\le i\le\ell,\ i\ \text{odd}\bigr\}
 \ \subseteq\ \Z_{\ge0}.
\]
If $t$ is fundamental, then $q$ is the regular class
$\sum_{V\in\Irr(\K)}|V|[V]$ and $\alpha=\FP(\K)=m$.
\end{main}

For any extremal datum there is a positive integer $e$ such that
\begin{equation}\label{eq:introid}
          \alpha=me+(1+t^{-1})c .
\end{equation}
Proposition~\ref{prop:identities} expresses $e$ as a sum of squared
multiplicities for right $A$-modules. The following bound holds for
every $m$, including those for which $t$ is a proper power.

\begin{main}[Universal Mixed-Sector Gap]\label{main:universal}
If $c>0$, then $m\ge3$ and
\begin{equation}\label{eq:maingap}
         e\ge14,\qquad \frac{\Delta}{\Delta_0}=\frac{\alpha}{m}\ge10+4\sqrt5 .
\end{equation}
Equality in either bound requires $(m,e,c)=(4,14,16)$.
\end{main}

Thus $\Delta/\Delta_0$ is an integer whenever it is less than
$10+4\sqrt5$. No mixed example is known to us. To constrain one,
we extend the reconstruction of \cite[Theorems B--D]{QF} to
nonintegral $\alpha$ by partitioning the $m$ actions on $r$.

\begin{main}[Sphericality and Quantum Permutation Reconstruction]\label{main:recon}
The category $\D$ has a unique pivotal structure. It is spherical, and
for a single root $x$ of $x^2=1+mx$ all simple dimensions satisfy
$\dim(Y)=a_Y+b_Yx$. There is a connected separable algebra $Q\in\K$
of dimension
\[
 m_0=\sum_{V\in\Irr(\K)}|V|\bk{X^2}{VX}
\]
and a fiber functor $T:\K\to\Vect$ with an algebra embedding
$T(Q)\simeq\C^{m_0}\hookrightarrow\C^m$.
The corresponding partition of the $m$ actions has blocks of
cardinality $m/m_0$. A transitive coaction of a finite quantum
permutation group on the blocks reconstructs $\la Q\ra\subseteq\K$.
One has $m_0=m$ if and only if $c=0$, in which case $\la Q\ra=\K$.
\end{main}

Here we use quantum permutation groups in the algebraic sense of
Bichon and of Banica--Bichon--Natale \cite{Bic,BBN}. In particular
$m_0\mid m$. For prime $m$ a mixed example would have $Q=\one$.

\subsection{How the gap arises}
In the pure case formal codegrees constrain the spectrum of $q$
through the full unit group of $\Q(t)$. In the mixed case the key
observation of Lemma~\ref{lem:order} holds for \emph{every} $m$.
With a prime denoting quadratic conjugation, it says
\[
                     \alpha/\alpha'\in t^{2\Z}.
\]
Indeed, $\Delta/\Delta'$ is the dimension of the Galois image of
the unit in the Drinfeld center. Forgetting to $\D$ puts this unit
in the order $\Z[t]$, whose least unit greater than one is $t$.
Even when $t$ is a proper power in the maximal order, the
intermediate powers do not enter the dimension ratio.

Write $\alpha/\alpha'=t^{2r}$ with $r\ge1$ in the mixed case.
For $r\ge2$ the lower bound $\Delta\ge\Delta_0^2$ follows directly.
For $r=1$ and odd $m$, the dimension has the form
$\Delta=(k/m)\Delta_0^2$ with $k$ a positive integer.
The central step of the proof is to exclude $k<m$ when $t$ is
fundamental. We use the same Galois object a second time, now through
its fusion powers and the second Frobenius--Schur indicator.

Sections~\ref{sec:data}--\ref{sec:blocks} establish Theorem~\ref{main:recon},
and Section~\ref{sec:pure} proves Theorem~\ref{main:spectrum}.
Sections~\ref{sec:units} and~\ref{sec:uniform} then prove
Theorem~\ref{main:gap} and Corollary~\ref{main:density}.
The orbit bound of Section~\ref{sec:orbit} and a spectral projection in
Section~\ref{sec:finite} complete the proof of Theorem~\ref{main:universal}.

\section{The rank-two data and the induction matrix}\label{sec:data}

We work over $\C$. All module categories are finite semisimple.
Algebras are unital. Write $\bk{V}{Y}$ for the multiplicity of
a simple $Y$ in $V$. We omit associativity and unit isomorphisms. We write
$\ddim{V}=\FP(V)$ and reserve $\dim$ for categorical dimension when
a spherical structure is in use. For module categories, internal Homs
and reconstruction we use \cite{EGNO,OstrikMod}.

\begin{definition}\label{def:data}
Fix $m\in\Z_{>0}$. An \emph{extremal rank-two datum} consists of a
complex fusion category $\D$ tensor-generated by a self-dual simple
$X\ne\one$, a connected separable algebra $A=\one\oplus X$, and a
left $\D$-module category $\M$ with precisely two simples $s,r$ satisfying
\eqref{eq:action}. We require that $r$ admit $m$ distinct left
$A$-actions in $\M$.
\end{definition}

Since every automorphism of $r$ is scalar, distinct actions give
nonisomorphic simple objects of $ {}_A\M$. Their carriers are all $r$.
Conversely, each such object specifies an action independent of the
identification of its carrier with $r$. The restriction to the
component generated by the target in the algebra-map problem gives
Definition~\ref{def:data} by \cite[Corollary 3.3]{EH} and
\cite[Section 6.1]{QF}.
All subsequent arguments start with this definition.

\begin{lemma}\label{lem:graph}
The simples in $ {}_A\M$ are $P_0,P_1,\ldots,P_m$, with restriction
and induction given by
\[
 UP_0=s\oplus r,\quad UP_i=r\ (i>0),\qquad
 As=P_0,\quad Ar=P_0\oplus\bigoplus_{i=1}^mP_i .
\]
\end{lemma}
\begin{proof}
Let $F_{\M}$ be the restriction matrix for left $A$-modules in
$\M$, with rows $s,r$. For the action matrix $N_X$ of
\eqref{eq:action}, free adjunction gives
$F_{\M}F_{\M}\tpose=I+N_X=\left(\begin{smallmatrix}1&1\\1&m+1\end{smallmatrix}\right)$. There is one column $(1,1)\tpose$ and the
prescribed actions use $m$ columns $(0,1)\tpose$. These exhaust the
diagonal entries. No column is zero.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.27cm,y=0.86cm,
 even/.style={circle,draw,fill=black,inner sep=1.9pt},
 odd/.style={circle,draw,fill=white,inner sep=2.5pt}]
\draw (0,0)--(2,0);
\foreach \v in {-1.05,-.35,.35,1.05}{\draw (2,0)--(3.42,\v);}
\node[even,label=left:$s$] at (0,0){};
\node[odd,label=above:$P_0$] at (1,0){};
\node[even,label=below:$r$] at (2,0){};
\foreach \v/\i in {1.05/1,.35/2,-.35/3,-1.05/4}
{\node[odd,label=right:$P_{\i}$] at (3.42,\v){};}
\end{tikzpicture}
\caption{The restriction tree for $m=4$. Solid vertices are simples of
$\M$ and open vertices are simples of $ {}_A\M$. The general tree has
$m$ leaves over $r$.}\label{fig:tree}
\end{figure}

We recall the dimension identities of \cite[Sections 2 and 3]{QF} in matrix
form. Normalize the positive dimension vector of $\M$ to $(1,t)$, as
forced by \eqref{eq:action}. Irrationality of $t$ gives
\begin{equation}\label{eq:coords}
 Ys=a_Ys\oplus b_Yr,\quad
 Yr=b_Ys\oplus(a_Y+mb_Y)r,\quad
 \ddim{Y}=a_Y+b_Yt .
\end{equation}
Indeed the first decomposition determines the dimension and the second
follows by multiplying it by $t$. These equalities are additive in
$Y$. Duality preserves both coordinates. Set $R=\iEnd_{\M}(s)$ and
$H=\iHom_{\M}(r,s)$. For simple $Y$ the defining property of internal Homs gives
\[
 [R:Y]=[Ys:s]=a_Y,\qquad [H:Y]=[Ys:r]=[Yr:s]=b_Y .
\]
Put $\Lambda=\sum_Y a_Y^2$. Thus $|R|=\alpha=\Lambda+ct$ and
$c=\dim_\C\Hom_{\D}(R,H)$. The integral simples are those with
$b_Y=0$. By positivity they span a fusion subcategory $\K$.
Write $\kappa=\FP(\K)$.
A nonintegral simple with $a_Y=0$ will be called \emph{pure of
type $t$}.

We now use the restriction matrix $F$ for right $A$-modules in
$\D$. Write $U\colon\D_A\to\D$ for the forgetful functor and take
$a_W,b_W$ to be the coordinates of $UW$. Put
\[
 F_{YW}=\bk{YA}{W}=\bk{UW}{Y},\qquad
 p_W=a_W,\quad u_W=(b_W-p_W)/m,\quad \delta_W=p_W-u_W .
\]
Use column vectors $a,b$ indexed by $\Irr(\D)$ and $p,u,\delta$ indexed
by $\Irr(\D_A)$. On the regular module $\D$, right multiplication
by $[X]$ has symmetric matrix $\NXreg$ in the basis of simples.

\begin{proposition}[Induction identities]\label{prop:identities}
The vector $u$ has nonnegative integral entries. One has
\begin{align}
 FF\tpose&=I+\NXreg,& F\tpose a&=p,& F\tpose b&=p+mu,\label{eq:F}\\
 Fu&=b,& F\delta&=a,& Fp&=a+b.\label{eq:rows}
\end{align}
For $e=u\tpose u$ and $N=b\tpose b$ the scalar identities are
\begin{align}
 N&=\Lambda+mc,& \alpha&=\Lambda+ct=me+(1+t^{-1})c,\label{eq:alpha}\\
 \Lambda&=me-(m-1)c,& p\tpose p&=\Lambda+c,\quad p\tpose u=c,\label{eq:L}\\
 \delta\tpose\delta&=(m+1)e-mc.&\label{eq:delta}
\end{align}
\end{proposition}
\begin{proof}
Fix $P=P_i$ with $i>0$. The weight of $W\ot_A P$ in $\M$ and
$\ddim{UW}$ are positive dimension functions on the indecomposable
category $\D_A$. Indeed the former is nonzero at $A$ and proportionality
follows by applying the positive regular matrix of $\D$. Their ratio
is $t/(1+t)$ at $W=A$. Taking the constant coefficient of
$(p_W+b_Wt)t/(1+t)$ gives $\bk{W\ot_A P}{s}=u_W$.

Free adjunction gives \eqref{eq:F}. Right multiplication by $X$
sends dimension coordinates $(a_Y,b_Y)$ to $(b_Y,a_Y+mb_Y)$, so
$\NXreg a=b$ and $\NXreg b=a+mb$. Multiplying \eqref{eq:F} by $a,b$ proves
\eqref{eq:rows}, and symmetry gives $b\tpose b=a\tpose \NXreg b=\Lambda+mc$.
Expanding $\sum_Y(a_Y+b_Yt)^2$ yields $\Delta=(\Lambda+ct)(1+t^2)$.
Finally $p\tpose u=a\tpose Fu=c$, $p\tpose p=a\tpose Fp=\Lambda+c$ and
$b\tpose b=u\tpose F\tpose b=c+me$. Substitution proves the rest.
\end{proof}

For $P=P_i$ with $i>0$, let $H_P$ be $H$ with the right
$A$-action by precomposition. Thus $UH_P=H$. For simple $W$,
\[
 [H_P:W]=[W\ot_A P:s]=u_W,\qquad e=\dim_\C\End_{\D_A}(H_P),
\]
by the balanced adjunction of \cite[Section 2.3]{QF}. In particular
$e$ is independent of the chosen leaf.

\begin{lemma}[Complementary modules]\label{lem:Z}
There is a simple right $A$-module $\Zr$ such that
\[
 XA=A\oplus \Zr,\qquad U\Zr=X^2-\one,\qquad
 (p_A,u_A)=(1,0),\qquad (p_{\Zr},u_{\Zr})=(0,1).
\]
The notation $X^2-\one$ denotes the complement of the unit.
In particular $[X^2:X]=1$, every nonunit constituent $Y$ of $X^2$
has $a_Y=0$, and $[X^2:Y]\le b_Y$ for such $Y$.
For $V$ simple in $\K$, the objects $VX$ and $XV$ are simple, with
no repetitions in either family. The free module $VA$ is simple with
carrier $V\oplus VX$.
\end{lemma}
\begin{proof}
The regular module is simple by connectedness and occurs once in
$XA$ by adjunction. The complementary carrier has coordinates $(0,m)$.
Every nonzero summand with first coordinate zero has second coordinate
a positive multiple of $m$ by Proposition~\ref{prop:identities}.
Thus the complement is simple. The equality
$\dim_\C\End_{\D_A}(XA)=1+[X^2:X]$ gives the multiplicity of $X$,
and $Fu=b$ gives the other multiplicity bound.
For $V,V'\in\Irr(\K)$, rigidity identifies $\Hom(VX,V'X)$ with
$\Hom(V,V'X^2)=\Hom(V,V')$, because $V'(X^2-\one)$ has zero first
coordinate. The other side follows by duality. The assertion for $VA$
follows by free adjunction since $VX$ is nonintegral.
\end{proof}

Write $\Zl=\Zr^*$ for the complementary simple left module in
$AX=A\oplus \Zl$. Here duals of modules are taken in the Morita
bicategory. The dual of the regular bridge is the opposite regular
bridge. In particular the carrier of $\Zl$ is again $X^2-\one$.
Applying $AX$ to $s$ and using Lemma~\ref{lem:graph} gives
\begin{equation}\label{eq:Ps}
                \Zl s\simeq\bigoplus_{i=1}^m P_i .
\end{equation}

\section{Spherical descent from a tree}\label{sec:sphere}

The following criterion applies to a component of a multifusion
category. The graph in its hypothesis can be different from the graph
of the generator in the regular representation. This distinction is
useful here, since the regular graph is unknown. A related use of trees
for module dimensions occurs in \cite[Proposition 10.8]{BPS}.

\begin{lemma}[Tree descent]\label{lem:tree}
Write $\mathcal C_{ij}=\one_i\mathcal C\one_j$ for the blocks of a
complex multifusion category. Let $h$ be simple in $\mathcal C_{ij}$,
and form the bipartite incidence graph of left multiplication by $h$
from $\mathcal C_{jk}$ to $\mathcal C_{ik}$. If a component containing
a vertex in $\mathcal C_{ik}$ is a tree with single edges, then
$\la hh^*\ra\subseteq\mathcal C_{ii}$ admits a spherical structure.
\end{lemma}
\begin{proof}
Use the spherical pivotalization of $\mathcal C$
\cite[Definition 7.21.9 and Corollary 7.21.10]{EGNO}.
Its forgetful functor has two lifts over each simple, corresponding
to the two signs of the isomorphism to the double dual. Changing
the sign on one factor changes the sign on every simple summand
of a product. Write a tilde for a chosen lift.

Choose lifts of $h$ and one vertex $s$ on the $\mathcal C_{ik}$ side.
Starting at $s$, lift adjacent vertices successively using multiplication
by $\widetilde h^*$ or $\widetilde h$. An edge to the predecessor uses
the already chosen lift by rigidity. All other edges lead to new
vertices, and multiplicity one picks a unique lift of each of them.
It follows that all powers of $\widetilde h\widetilde h^*$ take
$\widetilde s$ to sums supported on the chosen lifts.

If both lifts of a simple $Y$ occur in such powers, their products
with $\widetilde s$ are opposite sign translates. Both products are
nonzero, since $\one_i$ is a summand of $Y^*Y$. They cannot both be
supported on the chosen lifts. Thus the restriction of the forgetful
functor to $\la\widetilde h\widetilde h^*\ra$ hits each simple of
$\la hh^*\ra$ exactly once. It is fully faithful by semisimplicity,
and transports the spherical structure across this equivalence.
\end{proof}

\begin{proposition}\label{sph}
For an extremal rank-two datum, $\D$ admits a unique pivotal structure.
It is spherical, and either every simple spherical dimension equals
its FP dimension or all are obtained by the same quadratic conjugation.
\end{proposition}
\begin{proof}
Realize $\M\simeq\D_R$ with $R=\iEnd_{\M}(s)$ and $s$ identified
with the regular module \cite[Chapter 7]{EGNO}. In the multifusion
category of bimodules for the three algebras $\one,A,R$, take
$h={}_{\one}A_A$. It is simple and $hh^*=A$. On the blocks of
$(A,R)$- and $(\one,R)$-bimodules, $h$ forgets the left action
and $h^*$ induces it. Lemmas~\ref{lem:graph} and \ref{lem:tree}
therefore apply to $\D=\la A\ra$.

The complementary lift $\widetilde X$ in
$\widetilde h\widetilde h^*=\widetilde\one\oplus\widetilde X$ satisfies
\[
 \widetilde X\widetilde s=\widetilde r,\qquad
 \widetilde X\widetilde r=\widetilde s\oplus m\widetilde r .
\]
The scalar dimensions on composable blocks multiply and are nonzero
on simples. Consequently $x=\dim(\widetilde X)=
\dim(\widetilde r)/\dim(\widetilde s)$ satisfies $x^2=1+mx$.
The product of the selected lift of any $Y$ with $\widetilde s$ is
supported on the two chosen lifts, giving $\dim(Y)=a_Y+b_Yx$.
Finally two pivotal structures differ by a tensor automorphism of
the identity. Its scalar on $X$ equals its square since $[X^2:X]=1$.
This scalar is one and $X$ generates.
\end{proof}

In particular $\D$ is pseudo-unitary after a possible change of
scalars along an automorphism of $\C$ taking $x$ to $t$. This changes
neither the fusion rules nor the induction matrices. The categorical
global dimension of the original category is either $\Delta$ or
$\Delta'$, where a prime denotes the nontrivial automorphism of
$E=\Q(t)$.

\section{A quantum permutation action on equal blocks}\label{sec:blocks}

We construct the algebra of Theorem~\ref{main:recon} before imposing any
condition on $c$. The argument for $c=0$ in
\cite[Theorems C and D]{QF} identifies its fiber with all functions
on the leaves of Figure~\ref{fig:tree}. For arbitrary $c$ the fiber
is an algebra of functions constant on a partition of those leaves.

\subsection{The internal end}
Let $Q$ be the internal end of $\Zl$ for the right $\K$-action on
$ {}_A\D$, with evaluation $\Zl Q\to \Zl$. We use the
multiplication for which this is a right action. The algebra is
connected and separable by simplicity of $\Zl$ and semisimplicity of
its module component \cite[Chapter 7]{EGNO}. For $V\in\Irr(\K)$,
\begin{align}
 \Hom_\K(V,Q)&\simeq \Hom_{{}_A\D}(\Zl V,\Zl)
       \simeq \Hom_\D(XV,X^2-\one).\label{eq:Q}
\end{align}
Indeed $\Hom_{{}_A\D}(AV,\Zl)=0$ by Lemma~\ref{lem:Z}, so we can
replace $\Zl V$ by $AXV$ and use free adjunction. Duality identifies
the resulting multiplicity with $[V^*\Zr:\Zr]$. As $[V^*\Zr:\Zr]=[V\Zr:\Zr]$,
free adjunction on the right also gives
\begin{equation}\label{eq:m0}
    [Q:V]=[V\Zr:\Zr]=[X^2:VX],\qquad |Q|=m_0 .
\end{equation}
In particular $Q\simeq Q^*$ as an object. The full subcategory of
$\M$ generated additively by $s$ is stable under $\K$. It gives a
fiber functor
\[
             T(V)=\Hom_\M(s,Vs),\qquad
             T(V)\ot T(W)\longrightarrow T(VW),\quad
             f\ot g\longmapsto (\id_V\ot g) f .
\]
The map is an isomorphism since $Ws$ is a sum of copies of $s$.
The associativity of the action supplies coherence. Faithfulness
follows from semisimplicity and $\dim_\C T(V)=|V|$.

\begin{lemma}\label{lem:embed}
There is a natural algebra anti-monomorphism
\[
 T(Q)\longrightarrow\End_{{}_A\M}(\Zl s)\simeq\C^m.
\]
In particular $T(Q)\simeq\C^{m_0}$ as an algebra.
\end{lemma}
\begin{proof}
Let $\widehat Q$ be the internal end of $\Zl$ for the right
$\D$-action. The image of $Q\hookrightarrow\widehat Q$ is the
sum of the integral isotypic components,
as follows by representability. It respects multiplication by the
defining property of evaluation. Explicitly, in the linking category
$\widehat Q=(\Zl)^*\ot_A \Zl$. Adjunction gives
\[
 \Hom_\M(s,Qs)\hookrightarrow\Hom_\M(s,\widehat Qs)
       \simeq\End_{{}_A\M}(\Zl s).
\]
Writing $\mathrm{ev}\colon\Zl Q\to \Zl$ for evaluation, the composite sends $f$ to
$(\mathrm{ev}\ot\id_s)(\id_{\Zl}\ot f)$. The right action law and the tensor
constraint of $T$ reverse the order of multiplication. Equation
\eqref{eq:Ps} identifies the endomorphism algebra with $\C^m$,
so the image is commutative. A unital subalgebra of $\C^m$ is the
algebra of functions constant on the blocks of a partition. Its dimension
here is $m_0$.
\end{proof}

\subsection{Equal multiplicities}
The following argument also works without a choice of pivotal structure.

\begin{lemma}\label{lem:reldim}
For a connected separable algebra $Q$ in $\D$, a right $Q$-module $U$
and a left $Q$-module $V$, one has
\[
              |U\ot_Q V|=|U|\,|V|/|Q|
\]
where the dimensions are those of the underlying objects of $\D$.
\end{lemma}
\begin{proof}
For fixed nonzero $U$, the functions $V\mapsto|U\ot_Q V|$ and
$V\mapsto|V|$ on $ {}_Q\D$ transform under the right $\D$-action by
the FP character. The regular module $Q$ is simple and generates this
module category. The two functions are proportional by the positive
regular matrix, and evaluation at $V=Q$ gives the factor.
\end{proof}

\begin{proposition}\label{prop:partition}
Every block of the partition in Lemma~\ref{lem:embed} contains
$m/m_0$ leaves.
\end{proposition}
\begin{proof}
In $ {}_Q\M$ the free module $Qs$ has endomorphism algebra $T(Q)$
up to opposite multiplication. Therefore $Qs=\bigoplus_{j=1}^{m_0}S_j$
with pairwise distinct simple summands. The underlying object is
$m_0s$, so each $S_j$ restricts to $s$. The isomorphism
\[
             \Zl s\simeq \Zl\ot_Q(Qs)
                 \simeq\bigoplus_{j=1}^{m_0} \Zl\ot_Q S_j
\]
identifies the summands with the images of the primitive idempotents
from Lemma~\ref{lem:embed}. Indeed the endomorphism of $Qs$ induced
by $f:s\to Qs$ is right multiplication by $f$, and its image under
$\Zl\ot_Q-$ is exactly the endomorphism in that lemma.

Use $\M=\D_R$ and forget both outer actions when computing dimensions
in $\D$. Each $S_j$ has carrier $R$ and $|\Zl|=mt$. By
Lemma~\ref{lem:reldim} the carrier of $\Zl\ot_Q S_j$ has dimension
$mt|R|/m_0$. Every $P_i$ with $i>0$ has carrier of dimension $t|R|$
since it restricts to $r=Xs$. Comparing with \eqref{eq:Ps} proves
the assertion.
\end{proof}

\begin{corollary}\label{cor:quantum}
There is a Hopf algebra quotient
$A_s(m_0,\C)\twoheadrightarrow L_Q$ with
$\la Q\ra\simeq\Comod_{\rm fd}(L_Q)$. The coaction on $\C^{m_0}$
has scalar coinvariants and its matrix coefficients generate $L_Q$.
\end{corollary}
\begin{proof}
Tannaka duality gives $\K\simeq\Comod_{\rm fd}(L)$ with
$L=\End(T)^*$ \cite[Chapter 5]{EGNO}. The restriction of $T$ to $\la Q\ra$
reconstructs the Hopf subalgebra $L_Q\subseteq L$ spanned by the
coefficients of the objects of $\la Q\ra$.
The coinvariants are $\Hom_\K(\one,Q)=\C$. Bichon's theorem
\cite[Theorem 3.8]{Bic} makes the coefficient matrix magic, meaning
that every row and every column is a partition of unity by orthogonal
idempotents. Tensor generation gives surjectivity of the map from
the universal algebra of quantum permutations.
\end{proof}

\subsection{When all blocks are singletons}
We use $\K X$ for the additive closure of the $VX$ with $V$ integral.

\begin{lemma}\label{neighbor}
One has $m_0=m$ if and only if $c=0$. If $c>0$, there is a constituent
$Y$ of $X^2-\one$ outside $\K X$ and a simple $W$ in $YA$ satisfying
\begin{equation}\label{eq:neighbor}
    \delta_W>0,\qquad u_W>0,\qquad
    2\le \delta_W+u_W=p_W\le b_Y\le m-1 .
\end{equation}
\end{lemma}
\begin{proof}
If $c=0$, the sum of squared dimensions of the pure simples of type
$t$ is $t^2\Lambda=t^2\kappa$ by \eqref{eq:alpha}. The distinct $VX$ already
account for this sum, so $m_0=m$. Conversely, $m_0=m$ says that every
constituent of $X^2-\one$ lies in $\K X$. Equation~\eqref{eq:m0} gives
$X^2=\one\oplus QX$, and duality gives $QX=XQ$. All powers of $X$
therefore belong to the additive closure of $\la Q\ra$ and $\la Q\ra X$.
Since $X$ generates, $c=0$ and $\K=\la Q\ra$.

Suppose $c>0$ and choose such a constituent $Y$ outside $\K X$.
Then $a_Y=0$ and $b_Y\le m-1$ since $X$ occurs once. Every column
incident to $Y$ has $u_W>0$. Otherwise $b_W=p_W\ge b_Y$, while
$\sum_W F_{YW}p_W=b_Y$ by \eqref{eq:rows}. The carrier of that
column contains $Y$ once, and its remaining constituents are integral,
with positive total first coordinate. A simple integral constituent
$V$ gives $W\simeq VA$ by adjunction, forcing $Y=VX$.
Finally $F_{Y\Zr}>0$ and $\delta_{\Zr}=-1$. In the equality
$\sum_WF_{YW}\delta_W=0$ a positive term must occur, and $Fp=a+b$
bounds the corresponding $p_W$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:recon}]
Combine Proposition~\ref{sph}, Lemma~\ref{lem:embed},
Proposition~\ref{prop:partition}, Corollary~\ref{cor:quantum} and
Lemma~\ref{neighbor}.
\end{proof}

\begin{remark}
For $c=0$ one has $\la Q\ra=\K$, hence $L_Q=L$ as in
\cite[Theorem C]{QF}. For $c>0$ the block action reconstructs
$\la Q\ra$ and we make no assumption that $L_Q=L$. If $m$ is prime
in this case, $m_0=1$ and the block action is trivial.
\end{remark}

\Needspace{8\baselineskip}
\section{Spectral rigidity of the internal end}\label{sec:pure}

\subsection{The pure fusion ring}
To relate the spectrum of $[Q]$ to the formal codegrees of $\D$,
we recall \cite[Theorem C]{QF} for the algebra of Section~\ref{sec:blocks}.

\begin{proposition}\label{prop:pure}
Suppose $c=0$. Then $\kappa=\alpha=me$ and, with $B=K_0(\K)$,
$\xi=[X]$, $q=[Q]$, one has
\begin{equation}\label{eq:ring}
 K_0(\D)=B\oplus \xi B,\qquad
 \xi^2=1+\xi q,\quad \xi y=\sigma(y)\xi\quad (y\in B).
\end{equation}
Here $\sigma$ is induced by a tensor autoequivalence of $\K$ and
satisfies $\sigma^2=\id$ on $B$ and $\sigma(q)=q$.
\end{proposition}
\begin{proof}
The identities for $\kappa,\alpha$ follow from \eqref{eq:alpha}.
The two functors $V\mapsto XV$ and $V\mapsto VX$ are equivalences
from $\K$ to the additive complement of $\K$, by Lemmas~\ref{lem:Z}
and \ref{neighbor} and duality. Comparing them defines $\sigma$
with natural isomorphisms $XV\simeq\sigma(V)X$. Moving $X$ past
$V,W$ in succession and using full faithfulness of $-\ot X$ defines
the tensor constraint of $\sigma$. Comparing the two composites
for three factors gives the pentagon by associativity. Comparing
the integral parts of $X^2V$ and $\sigma^2(V)X^2$ gives
$\sigma^2(V)\simeq V$. The identities $X^2=\one\oplus XQ=\one\oplus QX$
were proved in Lemma~\ref{neighbor}, and imply $\sigma(q)=q$.
\end{proof}

\subsection{Formal codegrees and the proof of Theorem~\ref{main:spectrum}}
For a complexified fusion ring with distinguished basis $\mathcal B$,
write $\tau$ for the coefficient of the unit. In the convention of
\cite[Section 2.3]{O2}, the formal codegree $f_\pi$ of an irreducible
representation $\pi$ satisfies
\begin{equation}\label{eq:formal}
 \tau=\sum_{\pi}\frac{\Tr_\pi}{f_\pi},\qquad
 f_\pi\dim_\C\pi=\sum_{b\in\mathcal B}\Tr_\pi(b)\Tr_\pi(b^*).
\end{equation}
These identities follow by decomposing the symmetric trace into
matrix traces and using the dual bases $b,b^*$. For a spherical
fusion category, $f_\pi$ lies in the field generated by the simple
categorical dimensions, and the categorical global dimension divided
by $f_\pi$ is an algebraic integer \cite[Corollaries 2.14--2.15]{O2}.
By Proposition~\ref{sph} the two dimension fields here are $\Q$ for
$\K$ and $E=\Q(t)$ for $\D$.

\begin{proof}[Proof of Theorem~\ref{main:spectrum}]
Assume $c=0$ and write $t=\eta^\ell$ as in the statement.
In \eqref{eq:ring} we have $\xi^{-1}=\xi-q$. Thus
$q=\xi-\xi^{-1}$ and $qy=\sigma(y)q$, so $q^2$ is central in $B$.
Right multiplication by $q$ is positive semidefinite. By free
adjunction its entries are the dimensions of $\Hom_{\K_Q}(VQ,WQ)$,
so its matrix is the Gram matrix of the multiplicity vectors of
the free modules $VQ$. Hence it is the positive square root of multiplication
by $q^2$, a polynomial in that operator by spectral interpolation.
The faithful regular representation shows that $q$ itself is central.
Since $Q$ is self-dual and generates $\K$ by Theorem~\ref{main:recon}, the
matrix is irreducible. Its Perron eigenvalue $\FP(Q)=m$ is simple.

Let $\pi$ be irreducible over $B\ot_\Z\C$ with
$\pi(q)=\lambda I$ for $\lambda>0$. Then $\pi\sigma=\pi$. Choose the
positive root $u>1$ of $u^2=1+\lambda u$. The rule
$y+\xi z\mapsto \pi(y)+u\pi(z)$ defines a representation $\widehat\pi$
of the full ring, irreducible by restriction. The second identity
in \eqref{eq:formal} applied to the two copies of the basis gives
\[
                          f_{\widehat\pi}=(1+u^2) f_\pi.
\]
It follows that $u^2\in E$. The operator $\NXreg$ is symmetric integral
with integral inverse. Thus $u$ is a unit and every conjugate is
real and nonzero. In particular $u^2$ is totally positive, hence
$u^2=\eta^{2i}$ with $i>0$. The bound $i\le\ell$ follows from
$\lambda=u-u^{-1}\le m$, the Perron eigenvalue of $q$.
Moreover $\lambda^2=u^2+u^{-2}-2$ is a rational integer since
$u^2$ has norm one. Every conjugate of $\lambda$ occurs in the
positive semidefinite integral matrix of $q$, so $\lambda$ cannot
be a quadratic irrational with conjugate $-\lambda$. It is integral.
If $i$ were even, the conjugate of $\eta^i-\eta^{-i}$ would be
its negative, an impossibility.

When $\ell=1$ the only positive eigenvalue is $m$. Multiplication by
$q$ is therefore $m$ times the orthogonal projection onto the line
spanned by the regular element $R_\K=\sum_{V\in\Irr(\K)}|V|[V]$.
Applying this operator to the
unit gives $q=(m/\kappa)R_\K$. Connectedness says $[Q:\one]=1$, so
$q=R_\K$ and $\alpha=\kappa=m$ by Proposition~\ref{prop:pure}.
\end{proof}

\subsection{Odd order at the minimum}
The coaction at the minimum is regular.

\begin{proposition}[\cite{QF}, Theorem E]\label{prop:odd}
If $\alpha=m$ then $\K\simeq\Rep(G)$ for a group of order $m$,
and $Q\simeq R$ is the regular function algebra $\C^G$. For odd
$m$ one obtains \eqref{eq:HI}.
\end{proposition}
\begin{proof}[Proof sketch]
At the minimum $Q\simeq R$ and the coaction on $\C^m$ is regular
by \cite[Section 5.1]{QF}. For odd $m$, the formal codegree
argument of \cite[Theorem 5.1]{QF} forces $G$ to be abelian and
$\sigma$ to act by inversion on $\widehat G$. Now \eqref{eq:ring}
gives \eqref{eq:HI} with $\Gamma=\widehat G$.
\end{proof}

\Needspace{15\baselineskip}
\begin{example}[The two four-point examples]\label{ex:4442}
For $m=4$ one has $t=2+\sqrt5=((1+\sqrt5)/2)^3$. The $4442$
even part has $c=0$ but $\alpha=12>m$. Thus the implication
$c=0\Rightarrow\alpha=m$ in Theorem~\ref{main:spectrum} can fail
when $t$ is a proper power. Since $m$ is even, the example leaves
open whether Theorem~\ref{main:gap} extends to odd $m$ with
nonfundamental $t$.

The examples of
\cite[Proposition 6.2]{QF} arise from a generalized Haagerup category
for $C_2^2$ and its order-three equivariantization
\cite[Section 9]{Iz}, \cite[Section 7]{GI}. In the former $q$ is
the regular class, so its spectrum is $\{0,4\}$. In the latter the integral
simples are $\one,g,g^2,V$ with $g^3=\one$, $gV=V$ and
$V^2=\one+g+g^2+2V$. The square of the chosen lift is
$X^2=\one+X+VX$, so $q=1+[V]$. The integral ring is the
representation ring of $A_4$ and $q$ is its permutation character on
four letters. Its values $4,0,1,1$ give precisely the positive
eigenvalues $4$ and $1$ allowed by Theorem~\ref{main:spectrum}. This
identification is at the level of the ring and the distinguished class.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Category & $m_0$ & $e$ & $c$ & $\alpha$ & Length of $X^2$\\
\midrule
Generalized Haagerup for $C_2^2$ & 4 & 1 & 0 & 4 & 5\\
$4442$ even part & 4 & 3 & 0 & 12 & 3\\
\bottomrule
\end{tabular}
\end{center}
\end{example}

\section{Arithmetic recognition via quadratic units}\label{sec:units}

Write $D=m^2+4=f^2d$ with $d$ squarefree, so $E=\Q(\sqrt d)$.
The nontrivial conjugation sends $t$ to $t'=-1/t$. By
\cite[Corollary 1.3]{O1}, $\Delta$ is a $d$-number, meaning that
its principal ideal in the ring of all algebraic integers is Galois
invariant. Since both the quotient by a conjugate and its inverse
belong to $E$, they are units in $\calO_E$. In particular
\begin{equation}\label{eq:unit}
 \frac{\alpha}{\alpha'}=\frac{\Delta}{\Delta'}t^{-2}
                \in\calO_E^\times,\qquad
 \alpha'=\frac{\sum_Y(a_Y-b_Y/t)^2}{1+t^{-2}}\ge1 .
\end{equation}
The inequality uses just $\one,X$. In particular the unit is totally
positive and exceeds one when $c>0$.

\begin{lemma}\label{lem:order}
\bookmark[level=2,dest=theorem.\thetheorem]{Lemma \thetheorem. Units of the quadratic order}
For every $m$, $\alpha/\alpha'$ is a power of $t^2$.
\end{lemma}
\begin{proof}
Use the pseudo-unitary realization of Proposition~\ref{sph}.
In the normalized modular matrix of $\mathcal Z(\D)$ the first
row lists the dimensions divided by $\Delta$. Galois symmetry
sends it to a row up to sign \cite[Theorem II]{DLN}.
Applying an automorphism inducing conjugation on $E$ and reading
the first entry gives a simple central object of dimension
$\Delta/\Delta'$, since both dimensions are positive.
Forgetting to $\D$ puts $\Delta/\Delta'$ in $\Z[t]$. Its conjugate
is its inverse, so \eqref{eq:unit} is a unit of this order.

The least unit of $\Z[t]$ greater than one is $t$.
Indeed, if $1<u<t$ were a unit then $u-u'$ would be a positive
multiple of $\sqrt D$, whereas
$u-u'\le u+u^{-1}<t+t^{-1}=\sqrt D$.
Dividing by successive powers of $t$ now gives every positive
unit, and total positivity requires an even exponent.
\end{proof}

\begin{observation}
In fact $g^2\mid c$ for $g=m/\gcd(m,2)$. By Lemma~\ref{lem:order},
$\alpha=t^{2r}\alpha'$ for some $r\ge0$. Since $t^2\equiv1$
modulo $m\Z[t]$, we have
$\alpha-\alpha'=c(2t-m)\in m\Z[t]$. Thus $m\mid2c$, so $g\mid c$.
Also $g\mid\Lambda$ by \eqref{eq:L}. Applying the same congruence
to $\alpha/g\in\Z[t]$ gives $m\mid2(c/g)$, as required.
When $c>0$, Lemma~\ref{neighbor} gives $m\ge3$, so $g\ge2$ and
$c$ cannot be prime.
\end{observation}

\begin{proposition}\label{prop:rays}
Suppose $c>0$. Then
$\alpha/\alpha'=t^{2r}$ for an integer $r\ge1$. For $r\ge2$,
\begin{equation}\label{big}
             \alpha\ge t^4,\qquad \Delta\ge t^4(1+t^2)>m^6.
\end{equation}
If $r=1$ and $m$ is odd, there is an integer $k\ge1$ such that
\begin{equation}\label{ray}
 (\Lambda,c,e)=k(2m,m^2,m^2-m+2),\qquad \Delta=kmDt^2.
\end{equation}
If $r=1$ and $m$ is even then $\Delta\ge mDt^2/4>m^5/4$.
\end{proposition}
\begin{proof}
The first assertions follow from \eqref{eq:unit} and Lemma~\ref{lem:order}.
When $r=1$, the ratio $\alpha/(1+t^2)$ is rational because
$(1+t^2)/(1+t'^2)=t^2$. Now $1+t^2=2+mt$ and
$m\mid \Lambda-c$ by \eqref{eq:L}. For odd $m$ the two coefficients
$2,m$ are coprime, so $\alpha=h(2+mt)$ with integral $h>0$.
The congruence gives $m\mid h$. Writing $h=km$ and using
$(1+t^2)^2=Dt^2$ gives \eqref{ray}. For even $m$ one gets
$\alpha=h(1+(m/2)t)$ with $h$ integral. Since $m\mid h(1-m/2)$
and $\gcd(m,1-m/2)\le2$, we obtain $h\ge m/2$. Therefore
$\Delta\ge mDt^2/4>m^5/4$.
\end{proof}

\begin{lemma}\label{lem:fund}
Among $1\le m\le M$, the number with $t$ nonfundamental is
$O(M^{1/3})$ in total and $O(M^{1/5})$ for odd $m$.
If $D$ is squarefree then $t$ is fundamental.
\end{lemma}
\begin{proof}
Write $t=\eta^\ell$ with $\eta>1$ fundamental. If $\ell>1$, then $\ell\ge3$
is odd and $b=\eta-\eta^{-1}$ is a positive integer. We have
$b^\ell\le\eta^\ell-\eta^{-\ell}=m$ since
$(1-y)^\ell\le1-y^\ell$ for $0\le y\le1$. There are $O(\log M)$ possible
exponents because $\eta\ge(1+\sqrt5)/2$. Each pair $(b,\ell)$ determines
$m$. The exponent $3$ contributes at most $M^{1/3}$ values, all
even since $\eta^3-\eta^{-3}=b^3+3b$. The exponent $5$ contributes
at most $M^{1/5}$, and all larger exponents together contribute
$O(M^{1/7}\log M)$. If $D$ is squarefree then $m$ is odd,
$D\equiv1\bmod4$ and a smaller unit of norm $-1$ would give
$b^2+4=Dv^2$ for integers $0<b<m$ and $v>0$. This is impossible.
\end{proof}

\section{The Drinfeld center and the quadratic gap}\label{sec:uniform}

We now treat $r=1$ in Proposition~\ref{prop:rays}. Recall that
$\Delta=(k/m)\Delta_0^2$ in \eqref{ray}.

\begin{theorem}\label{thm:exclude}
\bookmark[level=2,dest=theorem.\thetheorem]{Theorem \thetheorem. Exclusion of small multipliers}
For odd $m$ and fundamental $t$, \eqref{ray} implies $k\ge m$,
equivalently $\Delta\ge\Delta_0^2$.
\end{theorem}

Assume the hypotheses of Theorem~\ref{thm:exclude} and suppose
for a contradiction that $1\le k<m$. We keep these assumptions
through Lemma~\ref{lem:fifth}. Then $m\ge3$ and
\begin{equation}\label{eq:smallcase}
 \alpha=km(1+t^2),\qquad \Delta=L t^2,\qquad L=kmD,\qquad
 \Delta/\Delta'=t^4 .
\end{equation}
Write $D=m^2+4=f^2d$ with $d$ squarefree. Thus $d\equiv5\bmod8$
and $[\calO_E:\Z[t]]=f$.
We use the pseudo-unitary realization of Proposition~\ref{sph}.
Table~\ref{tab:center} collects the notation for this section.

\begin{table}[ht]
\caption{Notation for the proof of Theorem~\ref{thm:exclude}.}\label{tab:center}
\bookmark[level=3,dest=table.\thetable]{Table \thetable. Notation for the proof}
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Symbol & Category or functor & Symbol & Meaning \\
\midrule
$\D$ & Ambient fusion category & $\Delta$ & $\FP(\D)=Lt^2$ \\
$\K$ & Integral subcategory of $\D$ & $D,E$ & $m^2+4,\ \Q(t)$ \\
$\mathcal C$ & Drinfeld center $\mathcal Z(\D)$ & $k,L$ & $m\Delta/\Delta_0^2,\ kmD$ \\
$F_0$ & Forgetful functor $\mathcal C\to\D$ & $G$ & Galois image of $\one$ in $\mathcal C$ \\
$\mathcal I$ & Integral subcategory of $\mathcal C$ & $h$ & $\FP(\mathcal I)$ \\
$\mathcal J$ & M\"uger centralizer $\mathcal I'$ in $\mathcal C$ & $d_i$ & $\FP(F_0(i))$ \\
$\mathcal T$ & Symmetric center $\mathcal I\cap\mathcal J$ of $\mathcal J$ &
$\lambda_i$ & Eigenvalue $\chi_i(G)$ \\
$\mathcal E$ & $\D_{F_0(B)}$ of Lemma~\ref{lem:condense} & $\Delta_B$ & $\FP(\mathcal E)=\Delta/|B|$ \\
\bottomrule
\end{tabular*}
\end{table}

\smallskip
\noindent\textit{Proof overview.}
The second Frobenius--Schur indicator gives $2km\ge m^2+1$.
We combine the fifth moment of the Galois object $G$ with a restriction on the prime
divisors of $k$ to show that $k\mid m$. These conclusions are
incompatible since every proper divisor of $m$ is at most $m/2$.

Forgetting $G$ to $\D$ first restricts the prime factors of $k$.
In the center, the eigenvalues of $G$ can have either sign.
Figure~\ref{fig:gap} shows how we use their residues twice.
At $p=2$, Proposition~\ref{prop:blocks} lets us prove $k$ odd
and apply the indicator bound. Comparing this bound with the
contributions of self-dual simples forces $\mathcal I=\Vect$.
At odd primes the same proposition then excludes prime factors
of $k$ outside $m$. The fifth moment controls their exponents.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,
  box/.style={draw=black!60,rounded corners=1.5pt,
    inner xsep=4pt,inner ysep=3pt,minimum height=11mm,
    font=\small,align=center},
  flow/.style={->,>=stealth,draw=black!80,line width=.5pt},
  tag/.style={font=\footnotesize,fill=white,inner sep=1.8pt}]
\node[box] (g) at (0,0) {$1\le k<m$\\$|G|=t^4$};
\node[box] (poly) at (-50,0) {Proposition~\ref{prop:kpoly}\\$k\mid m^2(m^2+3)$};
\node[box] (res) at (50,0) {Proposition~\ref{prop:blocks}\\Residue orthogonality};
\node[box] (odd) at (0,-19) {Proposition~\ref{prop:odd-k}\\$k$ is odd};
\node[box] (bound) at (-22,-37) {Lemma~\ref{lem:condense} ($b=1$)\\$2km\ge m^2+1$};
\node[box] (triv) at (22,-37) {Proposition~\ref{prop:trivial-I}\\$\mathcal I=\Vect$};
\node[box] (pr) at (0,-55) {Section~\ref{subsec:fifth}\\$p\mid k\ \Longrightarrow\ p\mid m$};
\node[box] (fifth) at (-50,-73) {Lemma~\ref{lem:fifth}\\Fifth moment \eqref{eq:fifth}};
\node[box,fill=black!4] (div) at (0,-73) {Integrality\\$k\mid m$};
\node[box,fill=black!4] (end) at (50,-73) {Contradiction\\with \eqref{eq:sum-real}};
\draw[flow] (g) -- (poly);
\draw[flow] (g) -- (res);
\draw[flow] (poly.south east) -- (odd.north west);
\draw[flow] (res.south west) -- node[tag] {$p=2$} (odd.north east);
\draw[flow] (odd) -- (bound);
\draw[flow] (bound) -- (triv);
\draw[flow] (triv) -- (pr);
\draw[flow,rounded corners=3pt] (poly) |- (pr);
\draw[flow,rounded corners=3pt] (res) -- node[tag] {odd $p$} (50,-55) -- (pr);
\draw[flow] (pr) -- (div);
\draw[flow] (fifth) -- (div);
\draw[flow] (div) -- (end);
\end{tikzpicture}
\caption{Proof of Theorem~\ref{thm:exclude}. The second indicator
and the fifth moment impose incompatible constraints on $k$.}
\label{fig:gap}
\bookmark[level=3,dest=figure.\thefigure]{Figure \thefigure. Proof diagram}
\end{figure}

\subsection{The Galois image of the unit}
For a simple label $i$ of $\mathcal C$ write
$d_i=|F_0(i)|=a_i+b_i t$. We use $0$ for the unit label,
$S$ for the \emph{normalized} unitary modular matrix and
$T=\operatorname{diag}(\theta_i)$ for the twists. Thus
$S_{0i}=d_i/\Delta$ and $\chi_i(j)=S_{ji}/S_{0i}$ are the
characters. We use the Verlinde formula and Galois symmetry
\cite[Chapter 8]{EGNO}, \cite[(4.2)--(4.3) and Lemma 4.2]{DLN}.
For a cyclotomic automorphism $\sigma$ restricting to conjugation on
$E$, the permutation $\widehat\sigma$ satisfies
\[
 \chi_{\widehat\sigma i}=\sigma\chi_i,\qquad
 S_{\widehat\sigma i,j}=\pm\sigma(S_{ij}),\qquad
 \theta_{\widehat\sigma i}=\sigma^2(\theta_i).
\]
Here the center has trivial anomaly, and we take the convention
$STS=T^{-1}ST^{-1}$. The label $G=\widehat\sigma 0$
depends only on conjugation on $E$. The sign in the unit row is
positive since $\Delta'>0$. The row of $G$ is real, so $G$ is
self-dual. Reading off the entries gives
\begin{equation}\label{eq:lambda}
 d_G=t^4,\qquad d_{\widehat\sigma i}=t^4|d_i'|,\qquad
 \lambda_i:=\chi_i(G)=t^4 d_i'/d_i.
\end{equation}
In particular $\lambda_{\widehat\sigma i}=\lambda_i^{-1}$.

Each $\lambda_i$ is an algebraic integer of norm one. Since $t$ is
fundamental of norm $-1$ and $|\lambda_i|,|\lambda_i^{-1}|\le t^4$,
the values are among $\pm t^{4-2j}$ for $0\le j\le4$.
For a positive sign, $d_i/t^j$ is rational for $j$ even and a
rational multiple of $\sqrt D$ for $j$ odd. For a negative sign
the parities interchange. The condition $d_i\in\Z[t]$, together
with $t^{-1}\in\Z[t]$ and $\sqrt D=2t-m$ primitive in this lattice,
gives the following table. Each entry is to be multiplied by a
positive integer.
\begin{center}
\begin{tabular}{@{}c cc@{}}
\toprule
 $j$ & $d_i$ for $\lambda_i=t^{4-2j}$ &
 $d_i$ for $\lambda_i=-t^{4-2j}$\\
\midrule
 $0$ & $1$ & ---\\
 $1$ & $1+t^2$ & $t$\\
 $2$ & $t^2$ & $t(1+t^2)$\\
 $3$ & $t^2(1+t^2)$ & $t^3$\\
 $4$ & $t^4$ & ---\\
\bottomrule
\end{tabular}
\end{center}
The negative sign at $j=0$ would give a negative constant
coefficient. At $j=4$ it is excluded by Galois symmetry.

Let $\mathcal I$ be the full fusion subcategory of integral objects
spanned by the integral simples of $\mathcal C$, and put
$h=\FP(\mathcal I)$. Equivalently its labels have $\lambda_i=t^4$.
Indeed, all simples of $\mathcal C$ have nonnegative coordinates,
so a tensor product of integral simples has only integral constituents.

\begin{lemma}\label{lem:integral-center}
The restriction of $F_0$ to $\mathcal I$ is fully faithful with
image in $\K$. Moreover $h\mid\kappa\mid km$.
\end{lemma}
\begin{proof}
Suppose a simple $V\in\mathcal I$ has the unit in $F_0(V)$.
Its unit isotypic summand is preserved by the half-braiding with $X$,
since for nontrivial simple $U\in\K$ neither $UX$ nor $XU$ contains
$X$ by Lemma~\ref{lem:Z}. This preservation extends to powers of $X$
and to their summands by naturality. Thus it defines a central
subobject, so $F_0(V)$ consists of copies of the unit. The half-braiding
with $X$ is now an invertible matrix $M$ on the multiplicity space.
Since $[X^2:X]=1$, naturality gives $M^2=M$. Thus $M=I$ and $V=\one$.
Applying this assertion to the simple summands of $V^*W$ for
$V,W\in\mathcal I$ proves full faithfulness. The fusion subcategory
dimension theorem gives $h\mid\kappa$ \cite[Chapter 7]{EGNO}.

The internal end $R_0$ of $s$ for the $\K$-action is the integral
part of $R$, a connected separable subalgebra of dimension $\kappa$.
The object $R\ot_{R_0}s$ of $\M$ has weight $\alpha/\kappa$ for
the weights $(1,t)$. Indeed in $\M=\D_R$ its carrier has dimension
$\alpha^2/\kappa$ by Lemma~\ref{lem:reldim}, and that of $s$ has
dimension $\alpha$. Thus $\alpha/\kappa\in\Z[t]$. Comparing the
two coordinates of $km(2+mt)$ gives $\kappa\mid km$ since $m$ is odd.
\end{proof}

\begin{proposition}\label{prop:kpoly}
One has $k\mid m^2(m^2+3)$. In particular $\gcd(km,D)=1$.
\end{proposition}
\begin{proof}
Put $C=[F_0(G)]$ in the complexified fusion ring of $\D$.
It is central. For each irreducible representation $\pi$, the
scalars by which the image of $F_0$ acts define a character
$\chi_i$ of the center's fusion ring for a label $i$ such that
$[F_0(i):\one]>0$ and $d_i=\Delta/f_\pi$
\cite[Remark 2.12 and Theorem 2.13]{O2}. The labels are distinct.
Every conjugate of $f_\pi$ is positive by the formal codegree
formula \eqref{eq:formal} applied to the conjugate representation.
Thus $C$ acts on $\pi$ by $\lambda_i>0$. The value $t^4$ occurs
only at the FP character by Lemma~\ref{lem:integral-center}, and
$t^{-4}$ only at its conjugate. The remaining values lie in
$\{1,t^2,t^{-2}\}$. The integral regular matrix of $C$ has unit
determinant, since its eigenvalues are algebraic units and positive.
In particular $C^{-1}$ belongs to the integral fusion ring.

Write $A_2=t^2+t^{-2}=m^2+2$, $A_4=t^4+t^{-4}=A_2^2-2$.
The integral element
\[
                 H=(C-1)(C+C^{-1}-A_2)
\]
annihilates all but the two dimension characters. Using the unit
trace $\tau$ of \eqref{eq:formal}, we obtain
\[
 \tau([X]H)=\frac{A_4-A_2}{kmD}
       \Tr_{E/\Q}\bigl(t(t^2-t^{-2})\bigr)
       =\frac{m^2(m^2+3)}{k}.
\]
Here $t^2-t^{-2}=m\sqrt D$ and $A_4-A_2=m^2(m^2+3)$.
Integrality gives the result.
\end{proof}

\subsection{Residues of the eigenvalues and primary twists}
We need an orthogonality statement for $\mathcal C$ without a
weak integrality assumption. We give the argument since the
block theorem of Burciu, Dong and Palcoux
\cite[Lemma 3.1 and Theorem 3.2]{BDP} is formulated in a
weakly integral setting. Their rotation argument applies here
using only powers of the single object $G$.

\begin{proposition}[Residue orthogonality for the Galois object]\label{prop:blocks}
\bookmark[level=3,dest=theorem.\thetheorem]{Proposition \thetheorem. Residue orthogonality for the Galois object}
Fix a rational prime $p$ and a prime above it in a cyclotomic
splitting field. Group the labels by the residues of $\lambda_i$.
For each such set $B$,
\begin{equation}\label{eq:blocks}
 \sum_{z\in B} S_{iz}\overline{S_{jz}}=0
                 \qquad\text{if }\theta_{i,p}\ne\theta_{j,p},
\end{equation}
where $\theta_{i,p}$ is the $p$-primary part of the twist.
Equivalently, $S^{-1} P S$ preserves the residue spaces for
every diagonal projector $P$ selecting a set of primary twists.
\end{proposition}

\begin{proof}
\emph{Step 1. The generalized indicator identity.}
Put $N=\operatorname{ord}(T)$ and $N_0=N/p^{v_p(N)}$.
For a label $i$ consider the generalized indicator
$L_q^i=\nu^{(i,i^*)}_{q,1}$ with insertion
$(i,i^*)\in\mathcal C\boxtimes\mathcal C^{\rm rev}
 \simeq\mathcal Z(\mathcal C)$.
This insertion has trivial twist. The functional is additive
\cite[Corollary 5.5]{NS2}. On the primitive character idempotent
$e_z$ it satisfies
\begin{equation}\label{eq:rotation}
       L_q^i(e_z)=\bigl|(ST^q S^{-1})_{iz}\bigr|^2 .
\end{equation}
Indeed \cite[Proposition 6.1]{NS2} gives
$L_q^i([c])=\sum_{a,b} S_{ia}S_{ib}(\theta_a/\theta_b)^q N_{ab}^c$,
where $N_{ab}^c=[ab:c]$. The second factor is
$\overline{S_{i^*b}}=S_{ib}$ because the second braiding is reversed.
Substitution of $e_z=S_{0z}^2\sum_c\overline{\chi_z(c)}[c]$
and multiplicativity of $\chi_z$ give
\[
 L_q^i(e_z)=
 \left(\sum_a S_{ia}\theta_a^q\overline{S_{az}}\right)
 \left(\sum_b S_{ib}\theta_b^{-q}\overline{S_{bz}}\right).
\]
Changing $b$ to $b^*$ makes the second factor the complex conjugate
of the first, proving \eqref{eq:rotation}.

\smallskip
\noindent\emph{Step 2. A congruence between rotation traces.}
Choose $b\ge\max(1,v_p(N))$ divisible by the residue degree of the
chosen prime and with $p^b\equiv1\bmod N_0$. For $n\ge2b$ let $\rho$
be the one-step rotation on
$\Hom_{\mathcal C}(i\ot i^*,G^{\ot N_0p^n})$ with the above insertion.
Grouping strands gives
\[
 \Tr(\rho^{p^n})=L_{N_0}^i(G^{p^n}),\qquad
 \Tr(\rho^{p^{n-b}})=L_{N_0p^b}^i(G^{p^{n-b}})
\]
by \cite[Lemmas 2.5, 2.7 and Proposition 2.8]{NS2}.
The trivial twist gives $\rho^{N_0p^n}=1$. All power traces belong
to $\Q(\zeta_N)$ by \cite[Proposition 5.7]{NS2} and
$\operatorname{FSexp}(\mathcal C)=N$ \cite[Theorem 7.7]{NS1}.
Newton's identities therefore give constant multiplicities on
Galois orbits over $\Q(\zeta_N)$.

The two powers agree on roots whose $p$-part has order at most
$p^{n-b}$. For a root with $p$-part of order $p^u$, $u>n-b$,
take its orbit under automorphisms fixing the $N_0$-part and acting
by exponents $1\bmod p^b$ on the $p$-part. They fix $\Q(\zeta_N)$.
The orbit has $p^{u-b}$ elements and each power is constant on it
since $u\le n$. Hence the difference of traces is divisible by
$p^{n-2b+1}$ in the ring of algebraic integers.

\smallskip
\noindent\emph{Step 3. Passage to Teichm\"uller representatives.}
In the completion at the chosen prime write $\lambda_z=\omega_z u_z$,
where $\omega_z$ is the unique root of unity of order prime to $p$
with the same residue and $u_z$ is a principal unit.
We have $\omega_z^{p^b}=\omega_z$ by the choice of $b$, and
$u_z^{p^a}\to1$ as $a\to\infty$. Thus as $n$ tends to infinity
through multiples of $b$, both $\lambda_z^{p^n}$ and
$\lambda_z^{p^{n-b}}$ tend to $\omega_z$.
Expand $[G]^a=\sum_z\lambda_z^a e_z$ in both traces. By
\eqref{eq:rotation}, the congruence in Step 2 and $N\mid N_0p^b$
give in the limit
\[
 \sum_z |(ST^{N_0}S^{-1})_{iz}|^2\omega_z=\omega_i .
\]
This is an equality of algebraic numbers. Extend the original complex
embedding to the $\omega_z$. Since $ST^{N_0}S^{-1}$ is unitary, the
left side is a convex combination of points on the unit circle.
Every nonzero entry in row $i$ therefore has $\omega_z=\omega_i$.

\smallskip
\noindent\emph{Step 4. Orthogonality of the primary twist spaces.}
Let $P_B$ be the diagonal projector onto a residue class $B$.
Step 3 says that $ST^{N_0}S^{-1}$ commutes with $P_B$.
Thus $S^{-1}P_BS$ commutes with $T^{N_0}$, whose eigenspaces
are exactly the primary twist spaces. The $(i,j)$ entry of
$S^{-1}P_BS$ is $\sum_{z\in B}\overline{S_{iz}}S_{jz}$ by symmetry
and unitarity. Taking conjugates proves \eqref{eq:blocks}.
Thus $SP_BS^{-1}$ commutes with each primary twist projector $P$,
or equivalently $S^{-1}PS$ commutes with $P_B$.
\end{proof}

\subsection{A bound from the second indicator}
We record the effect of passing to modules over a central algebra.
We will use it twice, first to remove the power of two in $k$,
then to control individual orbits of $\mathcal I$.

\begin{lemma}\label{lem:condense}
Let $B$ be a connected commutative separable algebra in $\mathcal I$,
and write $b=|B|$. If $km/b$ is odd, then
\begin{equation}\label{eq:indicator-bound}
                        2km/b\ge m^2+1 .
\end{equation}
In particular $b=1$ under this parity condition.
\end{lemma}
\begin{proof}
The dominant free module functor $\mathcal I\to\mathcal I_B$
has the forgetful functor as right adjoint. Hence
$\FP(\mathcal I_B)=h/b$ by \cite[Proposition 3.3 and Lemma 3.4]{BN}.
This rational algebraic integer gives $b\mid h$. By Lemma~\ref{lem:integral-center}, $F_0(B)$
is connected in $\D$. Use its central structure to form the
fusion category $\mathcal E=\D_{F_0(B)}$ with tensor product
over $F_0(B)$ \cite[Proposition 5.5(3)]{BN}.
Indeed the half-braiding supplies a compatible left action on
each right module, giving a full monoidal embedding in the
bimodule category. The free functor is tensor, and by separability
each module is a summand of a free one, hence rigid.
The bimodule category is Morita equivalent to $\D$ and thus
pseudo-unitary, as is its fusion subcategory $\mathcal E$
\cite[Chapters 7 and 9]{EGNO}.

Applying the same dimension formula to $\D\to\mathcal E$ gives
$\Delta_B=\FP(\mathcal E)=\Delta/b$. For a simple $U$ in
$\mathcal E$ the dimension of its carrier in $\D$ is
$b|U|$ by \cite[(3.2)]{BN}. Thus $|U|\in\calO_E$ and $b|U|\in\Z[t]$. Since $b\mid km$ and $\gcd(km,D)=1$, the index
$f$ is coprime to $b$. Thus we can write
$|U|=x_U+y_Ut$ with $x_U,y_U\in\Z_{\ge0}$.
The dimension character and its conjugate are distinct since
$\Delta_B\ne\Delta_B'$. Orthogonality gives
$\sum_U |U|\,|U|'=0$. Comparing coefficients in
$\sum_U |U|^2=\Delta_B$ now gives
\[
 \sum_U x_U^2=2km/b .
\]
Indeed if $A=\sum x_U^2$ and $C_1=\sum x_U y_U$, orthogonality
says $\sum y_U^2=A+mC_1$, whence
$\Delta_B=(A+C_1t)(1+t^2)$.

Since $km/b$ is odd, $\Delta_B$ is a unit above two and the
Frobenius--Schur exponent is odd by the categorical Cauchy theorem
\cite[Theorem 3.9]{BNRW}. This exponent is the twist order of
$\mathcal Z(\mathcal E)$ \cite[Theorem 5.5]{NS1}. The corresponding
cyclotomic field contains $E=\Q(\Delta_B)$ by
\cite[Proposition 5.7]{NS2}.
The automorphism raising roots of unity
of this order to their second powers acts on $E$ by conjugation,
since $d\equiv5\bmod8$. The same holds for its inverse.
Apply \cite[Theorem 4.4, (4.17)]{NSW} with $a=1$ and $n=2$.
Since $\nu_1(\mathcal E)=1$, we obtain
\[
                   \sum_U\nu_2(U)|U|=\Delta_B/\Delta_B'=t^4 .
\]
Taking constant coefficients and using $\nu_2(U)\in\{0,1,-1\}$
gives $m^2+1=\sum_U\nu_2(U)x_U\le\sum_U x_U^2$.
This proves \eqref{eq:indicator-bound}, which is incompatible
with $b\ge2$ since $k<m$.
\end{proof}

\subsection{Excluding even multipliers}
Suppose $k$ is even. Write $\mathcal J=\mathcal I'$ for the
M\"uger centralizer in $\mathcal C$. We show that every twist in
$\mathcal J$ has odd order. This requires some care because the
two signs in the eigenvalue table agree modulo two.

\begin{lemma}\label{lem:odd-twists}
If $Y$ is a simple of $\mathcal J$, then $\theta_{Y,2}=1$.
\end{lemma}
\begin{proof}
Modulo two, $t^2$ has order three since $m$ is odd. Hence the
possible eigenvalues group into the residue sets of Proposition~\ref{prop:blocks} as
\[
 \{t^4,t^{-2},-t^{-2}\},\qquad
 \{t^{-4},t^2,-t^2\},\qquad \{1,-1\}.
\]
Suppose $Y\in\mathcal J$ is simple with $\theta_{Y,2}\ne1$.
In the Verlinde sum
\[
                 [G^2:Y]=\sum_i \lambda_i^2 S_{0i}\overline{S_{Yi}}
\]
we can subtract a constant from $\lambda_i^2$ on each residue set
by \eqref{eq:blocks}. Subtract $t^{-4},t^4,1$, respectively. The
remaining labels are those of $\mathcal I$ and their images under
$\widehat\sigma$. For $i\in\mathcal I$,
$S_{Yi}=d_Yd_i/\Delta$ by centralization, and
$S_{Y,\widehat\sigma i}=d_Y'd_i/\Delta'$ by Galois symmetry.
The sign here is positive since $d_i/\Delta'>0$. We get
\begin{align}
 [G^2:Y]
 &=h\left((t^8-t^{-4})\frac{d_Y}{\Delta^2}
         +(t^{-8}-t^4)\frac{d_Y'}{(\Delta')^2}\right)\notag\\
 &=\frac{h(m^2+1)(m^2+3)}{k^2mD}\,(b_Y-ma_Y),
       \qquad d_Y=a_Y+b_Yt .\label{eq:active}
\end{align}
For the second equality use $t^6-t^{-6}=m\sqrt D(m^2+1)(m^2+3)$
and $t^{-2}d_Y-t^2 d_Y'=\sqrt D(b_Y-ma_Y)$.
Since $h\mid km$, $\gcd(km,D)=1$ and $3\nmid D$, integrality
forces $D\mid b_Y-ma_Y$.

We claim $d_Y'>0$. Otherwise the table gives
\[
 d_Y=nt,\quad nt^3,\quad\text{or}\quad nt(1+t^2)
             \qquad(n\in\Z_{>0}).
\]
Here $b_Y-ma_Y$ is $n,n,2n$, respectively, so $D\mid n$.
The last possibility is excluded since the modular formal codegree
$\Delta^2/d_Y^2=(km)^2 D/n^2$ would fail to be integral.
In either of the first two cases choose a prime $p\mid d$.
Such a prime exists since $D$ is nonsquare. At a prime above $p$
the codegree $\Delta^2/d_Y^2=(kmD/n)^2t^{\pm2}$ is a unit.
Indeed integrality and $D\mid n$ force $v_p(n)=v_p(D)$
since $\gcd(km,D)=1$. The character idempotent
\[
 e_Y=\frac{d_Y^2}{\Delta^2}\sum_i\overline{\chi_Y(i)}[i]
\]
is therefore locally integral. Inertia in a cyclotomic splitting
field containing $E$ fixes it. Indeed its image
under inertia has the same reduction, and distinct primitive
idempotents are orthogonal. A nonzero integral idempotent cannot
reduce to zero, as is seen by squaring repeatedly. Thus inertia
fixes $\chi_Y(G)$. But $p$ ramifies in $E$, so inertia maps
onto $\operatorname{Gal}(E/\Q)$, and $\chi_Y(G)=-t^{\pm2}$
generates $E$. This is a contradiction.

It remains to exclude positive $d_Y'$ as well. Let $v$ have entries
$d_i$ on $\mathcal I$ and zero elsewhere, and let $w$ have the
same entries at $\widehat\sigma i$ instead. The regular element of
$\mathcal I$ acts on a character by $h$ if the character restricts
to dimension and by zero otherwise. The centralizer criterion
\cite[Proposition C.3]{DGNO} therefore gives
\[
 (Sv)_Y=\mathbf 1_{Y\in\mathcal J}\,h d_Y/\Delta,\qquad
 (Sw)_Y=\mathbf 1_{Y\in\mathcal J}\,h d_Y'/\Delta'.
\]
The second equality follows by applying $\sigma$ to the first.
The vectors $v,w$ lie in different residue spaces. Projecting their
transforms to labels with nontrivial $2$-primary twist and applying
Proposition~\ref{prop:blocks} gives
\[
                \sum_{Y\in\Irr(\mathcal J),\ \theta_{Y,2}\ne1}
                              d_Y d_Y'=0 .
\]
Every term would be positive by the claim. Hence the sum is empty.
\end{proof}

\begin{proposition}\label{prop:odd-k}
The multiplier $k$ is odd.
\end{proposition}
\begin{proof}
Continue to suppose $k$ even. The symmetric center of $\mathcal J$
is $\mathcal T=\mathcal I\cap\mathcal J$ by double centralization
\cite[Theorem 3.10]{DGNO}.
Its twists have odd order by Lemma~\ref{lem:odd-twists}. Thus
$\mathcal T$ is Tannakian, since in the positive spherical structure
the twist on a symmetric category is the parity automorphism
\cite[Corollary 2.50 and its proof]{DGNO}.

Put $b=\FP(\mathcal T)$. Modularizing $\mathcal J$ by $\mathcal T$
gives a modular category of dimension $\Delta^2/(hb)$
\cite[Proposition 4.26 and Corollary 4.31(i)]{DGNO}. The regular
algebra is transparent with trivial twist, so the twists descend
\cite[Section 6.3]{DGNO}. They still have odd order since every
simple occurs in the image of the quotient functor as a summand.
The twist order equals the exponent by \cite[Theorem 7.7]{NS1}.
The categorical Cauchy theorem \cite[Theorem 3.9]{BNRW} now gives
\[
                   2v_2(k)=v_2(h)+v_2(b).
\]
Since $b\mid h\mid km$ and $m$ is odd, $v_2(b)=v_2(k)$.
Apply Lemma~\ref{lem:condense} to the regular function algebra of
$\mathcal T$. It gives $b=1$, contrary to $2\mid k$.
\end{proof}

\subsection{The integral part of the center}
We next use the action on $\M$. The crucial objects are the
self-dual simples for which $Ys$ contains $s$ exactly once.

\begin{lemma}\label{lem:one-copy}
If $Y$ is a simple of $\D$ and $a_Y=1$, then the objects $VY$
for simple $V\in\K$ are simple and pairwise distinct.
\end{lemma}
\begin{proof}
Let $B$ be the internal end of $Y$ for the left action of $\K$.
It is connected and separable, with evaluation $BY\to Y$.
Since $B$ is integral, it preserves the two isotypic summands
of $Ys\simeq s\oplus r^{\oplus b_Y}$. The unique copy of $s$
therefore acquires a left $B$-action. Form $Y^*\ot_B s$ in $\M$,
using the dual right action on $Y^*$. By Lemma~\ref{lem:reldim}
on carriers in $\D_R$, its weight is
\[
                        (1+b_Yt)/|B|\in\Z[t].
\]
As $|B|$ is a positive integer, this implies $B=\one$.
The assertion follows from
$\Hom_\D(VY,WY)\simeq\Hom_\K(W^*V,B)$.
\end{proof}

\begin{proposition}\label{prop:trivial-I}
One has $\mathcal I=\Vect$.
\end{proposition}
\begin{proof}
Since $k$ is odd, Lemma~\ref{lem:condense} with the unit algebra
and its proof give
\begin{equation}\label{eq:sum-real}
        2km\ge m^2+1,\qquad
        \sum_{Y\in\Irr(\D)}\nu_2(Y)a_Y=m^2+1 .
\end{equation}
Moreover $h\mid km$ is odd. The only self-dual simple of
$\mathcal I$ is its unit. Indeed the twists of $\mathcal Z(\mathcal I)$
have odd order by Cauchy and \cite[Theorem 5.5]{NS1},
and all simples of $\mathcal Z(\mathcal I)$ have integral dimension
by forgetting to $\mathcal I$. In the center formula for indicators
\cite[Theorem 4.1]{NS1}, squaring the twists therefore takes
$\nu_1$ to $\nu_2$ by a Galois automorphism. Thus
$\nu_2(V)=\nu_1(V)=0$ for every nonunit simple $V$ of $\mathcal I$.

Assume $h>1$. Identify $\mathcal I$ with its image in $\K$.
The $\mathcal I$-orbit of a simple $Y$ consists of the simples
occurring in $VY$ for $V\in\Irr(\mathcal I)$. For a self-dual
$Y$ with $a_Y=1$, Lemma~\ref{lem:one-copy} identifies this orbit
with the simple basis of $\mathcal I$.
Since $V$ has a half-braiding, $(VY)^*\simeq V^*Y$. Thus $Y$ is
the only self-dual object among these simples, whereas the orbit
contributes $\sum_V a_{VY}^2=\sum_V d_V^2=h$ to $\Lambda$.
On all remaining orbits each simple satisfies
$a_Y^2\ge2\nu_2(Y)a_Y$, since $\nu_2$ vanishes off the self-dual
simples. Summing gives $2km=\Lambda\ge2(m^2+1)$, contrary to $k<m$.
\end{proof}

\subsection{Odd primes and the fifth moment}\label{subsec:fifth}
We first dispose of primes outside $m$. Suppose that an odd prime
$p\mid k$ does not divide $m$. By Proposition~\ref{prop:kpoly},
$p\mid m^2+3$, so $p\ne3$. Modulo a prime above $p$, the element
$t^2$ has order three since $t^2+t^{-2}\equiv-1$.
Since $-1$ lies outside this group of order three, the residue
set of $t^4$ contains just the values $t^4,t^{-2}$. By Proposition~\ref{prop:trivial-I} the former
occurs only at the unit. If $\theta_{Y,p}\ne1$, apply
\eqref{eq:blocks} to rows $0,Y$ and $G,Y$, using $\theta_G=1$.
Subtracting $t^{-2}$ times the first equality from the second gives
\[
               (t^4-t^{-2})S_{00}\overline{S_{Y0}}=0,
\]
which is impossible. Thus $p$ does not divide the order of the twists.
This contradicts Cauchy since $p\mid\Delta$. Hence every prime of
$k$ divides $m$.

To control the valuations at these primes we use the multiplicities
of the unit in odd powers of $G$. The following identity is the
categorical counterpart of the odd-order Galois vacuum formula of
Coste and Gannon \cite[Section 3.3, after Corollary 6]{CG},
\cite[(12b)--(12c)]{Gan}. We include a proof in our conventions.

\begin{lemma}\label{lem:thirdmoment}
For every simple $Y$ in $\mathcal C$ one has $[G^2:Y]=\nu_2(Y)$.
In particular $[G^3:\one]=1$.
\end{lemma}
\begin{proof}
As $\Delta$ is a unit above two, the exponent $N$ is odd.
Take $\sigma$ inverse to squaring on the $N$-th roots of unity.
It restricts to conjugation on $E$ as before.
Apply $\sigma$ to the modular indicator formula
\cite[Theorem 7.5 and Remark 7.6]{NS1}. Since the second indicator is integral
and $\sigma(S_{0i})=S_{Gi}$, for every simple $Y$ of $\mathcal C$,
\[
 \nu_2(Y)=\sum_{i,j}S_{Gi}S_{Gj}\theta_i\theta_j^{-1}N_{ij}^Y
         =\sum_z |S_{Gz}|^2\,\frac{\overline{S_{Yz}}}{S_{0z}}
         =[G^2:Y].
\]
For the middle equality insert the Verlinde formula. The resulting
two factors are conjugate by dualizing $j$, since $G$ is self-dual.
Their product is $|(STS)_{Gz}|^2=|S_{Gz}|^2$ by
$STS=T^{-1}ST^{-1}$. The row of $G$ is real by \eqref{eq:lambda}.
Since $G$ is self-dual, its indicator is nonzero. Thus
$[G^3:\one]=[G^2:G]=\nu_2(G)=1$.
\end{proof}

\begin{lemma}[The fifth-moment identity]\label{lem:fifth}
\bookmark[level=3,dest=theorem.\thetheorem]{Lemma \thetheorem. The fifth-moment identity}
The multiplicity of the unit in the fifth power of $G$ is
\begin{equation}\label{eq:fifth}
        [G^5:\one]=(m^2+2)^2
             \left(1+\frac{m^2(m^2+1)(m^2+3)}{k^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Let $A_j=t^j+t^{-j}$ for even $j$, and put
$M_q=[G^q:\one]=\sum_i S_{0i}^2\lambda_i^q$.
For $j=1,2$ let $w_j$ be the sum of
$\operatorname{sgn}(d_i')d_i^2/t^{2j}$
over the labels in row $j$ of the eigenvalue table.
For odd $q$ the contribution of a label in row $j$ to $L^2 M_q$ is
\[
 L^2 S_{0i}^2\lambda_i^q
   =\operatorname{sgn}(d_i')\frac{d_i^2}{t^{2j}}\,
        t^{(4-2j)(q-1)} .
\]
Under $\widehat\sigma$ the label moves to row $4-j$ with the same
sign since $\lambda_{\widehat\sigma i}=\lambda_i^{-1}$. Its dimension
becomes $t^{4-2j}d_i$, so its mass $d_i^2/t^{2j}$ is unchanged.
Row zero consists only of the unit by Proposition~\ref{prop:trivial-I}.
Pairing rows $0,4$ and $1,3$, and counting row $2$ once, gives
\[
            L^2 M_q=A_{4(q-1)}+w_1 A_{2(q-1)}+w_2 .
\]
We have $M_1=0$ since $G\ne\one$ and $M_3=1$ by
Lemma~\ref{lem:thirdmoment}. Subtract the equation for
$q=1$ from those for $q=3,5$. Using $A_{2j}=A_j^2-2$ gives
\[
 \begin{aligned}
 L^2&=(A_4-2)(A_2^2+w_1),\\
 L^2 M_5&=(A_8-2)(A_4^2+w_1).
 \end{aligned}
\]
Since $A_4-2=m^2D$ and $L=kmD$, we have $A_2^2+w_1=k^2D$.
Substitute into the second equation and use
$A_4^2-A_2^2=m^2(m^2+3)(m^2+1)D$ to obtain \eqref{eq:fifth}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exclude}]
Fix a prime $p\mid m$. In \eqref{eq:fifth} the factors
$m^2+2$ and $m^2+1$ are $p$-units, while $v_p(m^2+3)$ is zero except at $3$, where it
is one. Integrality gives $2v_p(k)\le2v_p(m)+1$ and hence
$v_p(k)\le v_p(m)$. We have already shown that every prime of $k$ divides $m$.
Thus $k\mid m$.
A proper divisor of $m$ cannot satisfy $2km\ge m^2+1$ in
\eqref{eq:sum-real}. This is the desired contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:gap}]
For fundamental $t$, Theorem~\ref{main:spectrum} gives $\alpha=m$
when $c=0$. Conversely $\alpha=m$ forces $c=0$ by \eqref{eq:introid}
and $e\ge1$. Thus the pure case is precisely $\Delta=\Delta_0$.
For odd $m$, Proposition~\ref{prop:odd} identifies the fusion rules
at this minimum.

Suppose $c>0$ and $m$ is odd. For $r\ge2$ in Proposition~\ref{prop:rays},
\[
 \Delta\ge t^4(1+t^2)>\Delta_0^2
 \quad\text{since}\quad
 \frac{m^2(1+t^2)}{t^4}=(1-t^{-2})^2(1+t^{-2})<1 .
\]
For $r=1$, Theorem~\ref{thm:exclude} gives $k\ge m$. Hence
$\Delta=kmDt^2=(k/m)\Delta_0^2\ge\Delta_0^2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{main:density}]
Apply Lemma~\ref{lem:fund} and Theorem~\ref{main:gap}.
If $m$ is an odd prime and $t=\eta^\ell$ with $\ell>1$ odd, then
$b=\eta-\eta^{-1}$ divides $m$ by the recurrence for odd powers,
and $b<m$. Hence $b=1$ and $\eta=(1+\sqrt5)/2$.
The same divisibility applied to any proper divisor $u>1$ of $\ell$
would give a proper divisor $\eta^u-\eta^{-u}>1$ of $m$.
Thus $\ell$ is prime, and $\ell\ne3$ since $\varphi^3-\varphi^{-3}=4$.
Since $\ell=O(\log M)$ for $m\le M$, the
prime number theorem gives the asserted count. The divisibility
used here follows directly from
$(x^v-x^{-v})/(x-x^{-1})=\sum_{i=0}^{v-1}x^{v-1-2i}$,
which is an algebraic integer invariant under $x\mapsto-x^{-1}$
for odd $v$.
\end{proof}

\Needspace{10\baselineskip}
\section{Orbits of the integral subcategory}\label{sec:orbit}

We return to arbitrary $m$ to prove Theorem~\ref{main:universal}.
The arithmetic restrictions of Sections~\ref{sec:units}
and~\ref{sec:uniform} leave two small cases at $m=4,6$.
To control them, we compare the actions of
$\K$ on the rows and columns of the induction matrix.

An orbit means an indecomposable component of the restriction of
$\D$ or of $\D_A$ to the left action of $\K$. We use $i$ as a column
index and set
\[
       J=\{i:p_i u_i>0\},\qquad \Lambda-\kappa=\sum_{Y\ \mathrm{mixed}}a_Y^2 .
\]
Recall that $R_\K=\sum_{V\in\Irr(\K)}|V|[V]$ is the regular element
of the integral fusion ring.

\begin{lemma}\label{lem:orbit}
On each orbit the action matrix of $R_\K$ is $\kappa$ times the
orthogonal projection onto a positive line. On a row orbit the
nonzero restrictions of $a,b$ span this line. The same holds for
$p,u$ on column orbits. If $\calO$ is a mixed row orbit of weight
$C_{\calO}=\sum_{Y\in\calO}a_Y b_Y$, then
\begin{equation}\label{eq:weight}
      \kappa\le\sum_{Y\in\calO}(a_Y^2+b_Y^2)\le 1+C_{\calO}^2 .
\end{equation}
\end{lemma}
\begin{proof}
The regular matrix is symmetric by rigidity and positive on each
orbit since the composite of a path of actions is itself an action
by an object of $\K$. The identity $R_\K^2=\kappa R_\K$ and the
Perron--Frobenius theorem give the assertion about projections.
Tensoring by $V\in\K$ multiplies the dimension coordinates by $|V|$,
both for objects and for carriers. Thus the indicated vectors are
eigenvectors whenever nonzero.

The diagonal entry at $Y$ is
$\sum_{V\in\Irr(\K)} |V|[YY^*:V]$ by reciprocity. This is bounded by
the first coordinate $a_Y^2+b_Y^2$ of $YY^*$. Take the trace on
$\calO$ to obtain the first inequality. For positive integers $a,b$,
$(a^2-1)(b^2-1)\ge0$ gives $a^2+b^2\le1+(ab)^2$. Summing and using
$2uv\ge1$ for any two positive weights $u,v$ proves the second.
\end{proof}

\begin{proposition}\label{project}
Let $\calO_{\Zr}$ be the orbit of $\Zr$ in $\D_A$ and put
$U_{\Zr}=\sum_{i\in\calO_{\Zr}}u_i^2$. Then $\kappa=m_0 U_{\Zr}$. If $c>0$,
\begin{equation}\label{eq:strong}
    \frac{\kappa}{m-2}+\frac{c^2}{\Lambda-\kappa+c}
    \ \le\ \frac{\kappa}{m_0}+\frac{c^2}{\Lambda-\kappa+c}\ \le\ e .
\end{equation}
Equality throughout forces $m_0=m-2$. All columns with $p_i=0$ then
belong to $\calO_{\Zr}$, all columns with $u_i=0$ are free integral
columns $VA$, and $p_i/u_i$ is constant on $J$.
\end{proposition}
\begin{proof}
The diagonal entry of $R_\K$ at $\Zr$ equals $m_0$ by \eqref{eq:m0}.
The projection description gives the same entry as $\kappa/U_{\Zr}$,
since $u_{\Zr}=1$. This proves the identity. Every column of $\calO_{\Zr}$
has zero first coordinate. The columns $VA$ have $u=0$ and
$p=|V|$, so they account for $\kappa$ in $p\tpose p$. Hence
\begin{equation}\label{eq:CS}
 c^2=\left(\sum_{i\in J}p_i u_i\right)^2
 \le \left(\sum_{i\in J}p_i^2\right)\left(\sum_{i\in J}u_i^2\right)
 \le (\Lambda-\kappa+c)(e-U_{\Zr}).
\end{equation}
By Lemma~\ref{neighbor}, at least two units of the second coordinate
of $X^2-\one$ come from outside $\K X$. Thus $m_0\le m-2$. This
proves \eqref{eq:strong} with the stated equality conditions.
\end{proof}

In the mixed case $m_0$ is also a proper divisor of $m$ by
Theorem~\ref{main:recon}, so $m_0\le m/p_{\min}(m)$ for the least
prime divisor $p_{\min}(m)$ of $m$. For prime $m$ the bound becomes
$\kappa+c^2/(\Lambda-\kappa+c)\le e$.

\Needspace{21\baselineskip}
\section{Spectral weights and the absolute gap}\label{sec:finite}

At $m=6$ the orbit bound \eqref{eq:strong} will suffice.
At $m=4$ we also need the weight of the $-1$ eigenspace of
$\NXreg$ at the unit. We compute it directly from the induction matrix.

\begin{lemma}\label{lem:smallfour}
The parameters $(m,\Lambda,c,e)=(4,4,8,7)$ are impossible.
\end{lemma}
\begin{proof}
The orbit inequality \eqref{eq:strong} implies $\kappa=m_0=1$,
since $\kappa\ge2$ would give $e\ge1+64/10>7$.
We have $\delta\tpose\delta=3$ and $u\tpose\delta=1$.
The columns $A,\Zr$ already contribute $1,-1$ to $\delta$.
Thus there is exactly one further nonzero entry, necessarily $+1$
at a column $W$ with $u_W=2$ and $p_W=3$.
By Lemma~\ref{neighbor} some constituent $Y$ of $X^2-\one$
outside $\K X$ is incident to $W$. Hence $p_W\le b_Y\le m-1$
forces $b_Y=3$,
and comparison of second coordinates gives
$X^2=\one\oplus X\oplus Y$. At row $Y$ the columns $\Zr,W$
already account for all of $b_Y$ in $Fu=b$. Both occur once,
and Lemma~\ref{neighbor}'s proof excludes any incident column
with $u=0$.

Write $F_i$ for column $i$ and $v$ for the unit basis vector.
Use $\mathbf e_i$ for the column-indexed basis vectors. Then
\[
 F\tpose v=\mathbf e_A,\qquad
 F\tpose F_A=2\mathbf e_A+\mathbf e_{\Zr},\qquad
 F\tpose F_{\Zr}=\mathbf e_A+2\mathbf e_{\Zr}+\mathbf e_W .
\]
The vector $z=24v-12F_A+4F_{\Zr}+b-5a$ satisfies $F\tpose z=0$
since $F\tpose(b-5a)=-4\delta$. Also $z-24v\in\operatorname{im} F$
by \eqref{eq:rows}. Thus the orthogonal projection of $v$ onto
$\ker F\tpose$ is $z/24$, regardless of the other columns.

By \eqref{eq:F} this is the $-1$ eigenspace of $\NXreg$.
Its spectral weight at the unit is $v\tpose z/24=7/24$.
On the other hand, the spectral projector is a polynomial in
$\NXreg$. Applying \eqref{eq:formal} to the same polynomial in
$[X]$ expresses the weight as a sum of the ranks of the projectors
in the irreducible representations divided by their formal codegrees.
By \cite[Corollary 2.14]{O2}, the weight times $\Delta$ must be an
algebraic integer. This is impossible since $\Delta=40t^2$ and
$t$ is a unit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:universal}]
Lemma~\ref{neighbor} gives $m\ge3$. By \eqref{eq:delta},
$c\le(1+1/m)e$, so \eqref{eq:alpha} gives $\alpha<(m+2)e$.
For $r\ge2$ in Proposition~\ref{prop:rays} we have $\alpha\ge t^4$.
Thus $e>m^4/(m+2)$ and $\alpha/m>m^3$, which suffice.

Suppose $r=1$. For odd $m\ge5$, \eqref{ray} gives
$e\ge m^2-m+2$ and $\alpha/m\ge1+t^2$. For $m=3$, $D=13$
is squarefree, so Lemma~\ref{lem:fund} and Theorem~\ref{thm:exclude}
give $k\ge3$, and both bounds follow.

For even $m$, the proof of Proposition~\ref{prop:rays} gives
\[
 \frac{\alpha}{m}=\frac{h}{m}(1+mt/2),\qquad
 e=\frac{h}{m}\bigl(1+m(m-1)/2\bigr),\qquad
 \frac{m}{\gcd(m,1-m/2)}\mid h .
\]
For $4\mid m$ we have $h\ge m$, and for $m\equiv2\bmod4$
we have $h\ge m/2$. These estimates suffice for $m\ge8$.
At $m=6$ the smallest possibility $h=3$ gives
$(\Lambda,c,e)=(3,9,8)$, contradicting
$e\ge1+81/11$ by \eqref{eq:strong}. Thus $h\ge6$.
At $m=4$ Lemma~\ref{lem:smallfour} excludes $h=4$, leaving
$h\ge8$. Substitution gives the claimed bounds. Equality in either
requires $m=4$ and $h=8$, hence $(\Lambda,c,e)=(8,16,14)$.
\end{proof}

\section{Questions and examples beyond the bounds}\label{sec:questions}

\subsection{The next mixed dimension}
For odd $m$ and fundamental $t$, Theorem~\ref{main:gap} leaves open
whether the square endpoint $\Delta=\Delta_0^2=m^2(m^2+4)t^2$ can occur.
It would require $k=m$ in \eqref{ray}. In that case the second
indicator still gives $\sum_Y\nu_2(Y)a_Y=m^2+1$, and the orbit
argument of Proposition~\ref{prop:trivial-I} still forces a trivial
integral part of the center. More generally, can $c$ ever be positive?
At nonfundamental $t$, the spectrum in Section~\ref{sec:uniform}
may have additional values. Does $\Delta<\Delta_0^2$ still force \eqref{eq:HI}
at the Lucas primes left open by Corollary~\ref{main:density}?

\subsection{Block actions and quotients}
When $c=0$ and $\alpha>m$, Theorem~\ref{main:spectrum} forces $t$ to be a
proper odd power of a smaller norm-minus-one unit. It is natural to
ask which transitive coactions of dimension $me$ meet the spectral
condition of that theorem, even for $e=2,3$. In Example~\ref{ex:4442},
forgetting equivariance gives a dominant tensor functor to a category
of dimension $m(1+t^2)$ and preserves the given actions on the module
object. Does an analogous functor exist for other pure data?
In the mixed case one can instead ask which proper partitions from
Theorem~\ref{main:recon} can occur. The construction acts on the blocks.
It supplies no canonical permutation action on individual points
inside a block.

\subsection{Even order}
For even $m$ we still obtain $\K\simeq\Rep(G)$ at the minimum.
For a nonidentity conjugacy class fixed by $\sigma$, the formal
codegree $2|C_G(g)|$ in the proof of \cite[Theorem 5.1]{QF} need
no longer be excluded at the prime two. Two distinct questions remain. Must $G$ be abelian? If so,
must the induced involution of its character group be inversion?
The criterion of \cite[Proposition 5.2 and Corollary 5.3]{QF}
separates these questions using the length of $X^2$ and self-duality
of the noninvertible simples.

\section*{Acknowledgements}
The author used a generative AI tool (AI) to develop and check arguments
involving the Drinfeld center, indicators and quadratic units,
to revise the exposition and to check references.

\end{document}